\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.88]{helvet}
\usepackage[final,protrusion=true,expansion=true]{microtype}
\usepackage[a4paper,textwidth=153mm,top=27mm,bottom=26mm,
            headheight=16pt,headsep=14pt,footskip=30pt]{geometry}
\usepackage{graphicx,booktabs,xcolor,caption,fancyhdr,needspace,titlesec}
\usepackage[round,authoryear]{natbib}
\usepackage{tikz}
\usepackage{hyperref}
\newcommand{\byline}{}
\usepackage{bookmark}
\definecolor{accent}{HTML}{18516A}
\definecolor{ink}{HTML}{152F42}
\definecolor{slate}{HTML}{475F6E}
\definecolor{hairline}{HTML}{A8BCC6}
\hypersetup{
  pdftitle={Placing Intermediate Labels to Predict Permutation Powers},
  pdfauthor={},pdfsubject={Preprint},pdflang={en},
  colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
  pdfstartview=FitH,pdfdisplaydoctitle=true}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1.5pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 1pt minus 1pt}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\color{slate}\thepage}%
  }

\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\normalfont\fontsize{15.5}{18.5}\selectfont\bfseries\color{ink}}
  {\color{accent}\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\fontsize{12.2}{15.5}\selectfont\bfseries\color{ink}}
  {\color{accent}\thesubsection}{.7em}{}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{17pt plus 2pt minus 2pt}{7.5pt}
\titlespacing*{\subsection}{0pt}{12pt plus 1pt minus 2pt}{5pt}
\titlespacing*{\paragraph}{0pt}{8pt plus 1pt minus 1pt}{.55em}
\newcommand{\preprinttitle}{%
  \thispagestyle{first}%
  \pdfbookmark[1]{Abstract}{abstract}%
  \begingroup\centering
  {\sffamily\color{accent}\fontsize{9}{11}\selectfont\bfseries
   \textls[190]{PREPRINT}\par}
  \vspace{11pt}
  {\fontsize{19.65}{24.8}\selectfont\bfseries\color{ink}
   Placing Intermediate Labels\\
   to Predict Permutation Powers\par}
  \ifx\byline\empty\else\vspace{7pt}{\large\byline\par}\fi
  \endgroup
  \vspace{15pt}}
\renewenvironment{abstract}{%
 \par\begingroup\setlength{\leftskip}{16pt}\setlength{\rightskip}{16pt}%
 {\centering\color{ink}\bfseries Abstract\par}\vspace{4pt}%
 \fontsize{10.4}{13.1}\selectfont\noindent}{\par\endgroup\vspace{2pt}}

\newcounter{theorem}
\newenvironment{theorem}[1][]{%
  \par\addvspace{13pt}\noindent\begin{minipage}{\linewidth}%
  \refstepcounter{theorem}%
  \bookmark[level=2,dest=theorem.\thetheorem]{Theorem \thetheorem. #1}%
  \vspace{2pt}\fontsize{11.7}{14.6}\selectfont
  \noindent{\color{accent}\bfseries Theorem \thetheorem.}\enspace
  {\bfseries\color{ink}#1}\par\vspace{3pt}\normalsize%
  \setlength{\parskip}{3pt}\setlength{\parindent}{0pt}%
  \setlength{\abovedisplayskip}{8pt}\setlength{\belowdisplayskip}{8pt}%
  \setlength{\abovedisplayshortskip}{4pt}\setlength{\belowdisplayshortskip}{5pt}%
  \noindent\ignorespaces}{%
  \par\vspace{7pt}{\color{hairline}\hrule height .55pt}%
  \end{minipage}\par\addvspace{11pt}}

\renewcommand{\bibfont}{\small}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\dd}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\calD}{\mathcal D}
\begin{document}
\preprinttitle

\begin{abstract}
A teacher knows one composition of two unknown permutations and can reveal the intermediate value on a fixed number of rows. The reverse composition is observed with independent omissions. Which rows should the teacher label if the learner will iterate one of the permutations? This question arose during a Machine Learning course. For a single cycle with $m$ labels on $n$ entities, as $m$ and $n/m$ grow, the recovery threshold in expected omissions has order $\min\{m^{2/3},(mn)^{1/4}\}$. In the critical regime, even spacing is asymptotically optimal for recovery and Bayes prediction at depths proportional to $m$, even among sequential policies that see earlier answers before omissions. We derive the critical constants and a branching process for the largest posterior answer probability. For a uniform random product, missed cycles cause a further loss under random labelling. A learner retaining only propagated entries can incur long-chain error already at order $\sqrt m$ omissions, while both one-step and full-data Bayes errors vanish.
\end{abstract}
\medskip
{\small\noindent\textbf{2020 Mathematics Subject Classification.} Primary 60C05. Secondary 05A05, 68Q32.\par}

\section{How far can a missing label matter?}
Suppose every person in a fictional population has one mentor and one successor, and both relations are bijective. One table lists the mentor of each person's successor. A second, incomplete table lists the successor of each person's mentor. A teacher can write down the intermediate name on $m$ rows of the first table. Which rows help a learner follow the mentor relation many times? The question is motivated by tests of reusable composition in looped transformers \citep{wang}.

There is no advantage in counting distinct inputs or intermediate names. Every choice of $m$ rows covers exactly $m$ of each. The complete answers supply a more useful notion of distance. Follow the permutation defined by the first table and measure gaps between labels along its cycles.

Consider one cycle with $32{,}768$ people, 512 intermediate labels and 64 omissions in expectation. In paired simulations the best one-step guess errs less than $0.2\%$ of the time for either evenly spaced or uniformly sampled labels. After 512 steps, the estimated Bayes errors are $5.37\%$ and $26.39\%$, respectively. Which information accounts for the difference?

Two missing rows can isolate a stretch of unknown entries. A learner with both tables can often place the stretch by its length alone. It can fail when \emph{another} stretch has the same length or when three omissions allow two stretches to trade places. A learner that keeps only entries reached by propagation already loses the isolated stretch. This distinction gives two different scales for the onset of long-chain error.

Sections~2--5 derive recovery and prediction limits, even beyond the birthday scale. Section~6 quantifies what propagation discards. Section~7 reports finite simulations and a negative test in a shared-weight transformer.

\clearpage
\section{Two orders of the same operations}
Let $A,B$ be permutations of $n$ named entities, with composition read right to left. The complete training table is $Q=AB$. The second table is $P=BA$. Fix a public $Q$ and draw $A$ uniformly, setting $B=A^{-1}Q$. Equivalently, start with independent uniform operations and condition on their product. We first take $Q$ to be one cycle and later remove that restriction.

\paragraph{Label protocol.}
A teacher selects $m$ distinct rows $y$ of $Q$ and reveals $B(y)$ on each. It can use the complete $Q$, private randomness and all previously revealed middle answers. It has no other access to the operations. After selection, each row of $P$ is omitted independently with probability $q$. The learner sees both tables with the omissions, and the annotated rows. Selection can be replayed given its random seed, which may be public. The test input $x$ is independent and uniform. We ask for $A^h(x)$, a repeated relation absent from the two training orders for $h\ge2$.

\paragraph{Performance.}
Let $\calD$ denote the observations and let $\pi$ be the conditional law of $A^h(x)$ given $\calD,x$. We study the probability $U$ that the pair of operations is uniquely determined and the two Bayes risks
\begin{equation}\label{risk}
 E_h=1-\E\max_j\pi_j,\qquad
 V_h=1-\E\sum_j\pi_j^2 .
\end{equation}
The first is the error probability of a best single guess. The second is the minimum expected squared Euclidean loss for predicting the answer's indicator vector. It also equals the probability of disagreement between two independent posterior answers. Pointwise $\sum\pi_j^2\le\max\pi_j$ and $\sum\pi_j^2\ge(\max\pi_j)^2$, so $V_h/2\le E_h\le V_h$.

\paragraph{Where to put the labels.}
The middle answer $B(y)$ gives $A^{-1}(z)$ at the known position $z=Q(y)$. We call $z$ an anchor. Even placement spaces these positions around $Q$ with gaps differing by at most one edge. Uniform placement chooses a uniform subset of size $m$. Both use the same number of intermediate labels.

\paragraph{How a gap becomes ambiguous.}
Write $z=A(x)$, so an observed row of $P$ imposes $A(P(x))=Q(z)$. A missing row removes one adjacency requirement on $Q$. Think of the missing adjacencies as cuts. The paths left between cuts must fit together, but the observations may permit several orders, as Figure~\ref{pieces} illustrates.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=1.05cm,y=.85cm,font=\footnotesize\sffamily]
\definecolor{copper}{HTML}{A84A2C}
\foreach \row/\lab in {1/True order,0/Another fit}{
 \node[anchor=east,text=slate] at (-.4,\row) {\lab};
 \foreach \x in {0,10} {\fill[ink] (\x,\row) circle (2.7pt);}
 \foreach \x in {0,9} {\draw[slate,line width=.9pt] (\x,\row)--++(1,0);}
 \foreach \x in {1,9} {\fill[slate] (\x,\row) circle (2pt);}
}
\foreach \x in {0,10} {\node[above,text=ink] at (\x,1.08) {anchor};}
\foreach \y/\l/\r/\c/\lab in {1/2/4/accent/3,1/5/8/copper/4,0/2/5/copper/4,0/6/8/accent/3}{
 \draw[\c,line width=1.2pt] (\l,\y)--(\r,\y);
 \foreach \x in {\l,...,\r} {\fill[\c] (\x,\y) circle (2.3pt);}
 \node[above,text=\c] at ({(\l+\r)/2},\y+.04){\lab\ vertices};
}
\foreach \x/\y in {1/1,4/1,8/1,1/0,5/0,8/0}{
 \draw[slate!70,densely dashed] (\x,\y)--++(1,0);
 \draw[ink,line width=.85pt] (\x+.43,\y-.12)--++(.14,.24);
}
\end{tikzpicture}
\caption{A gap of ten edges, drawn in output coordinates. Three missing edges (slashes) leave two movable paths. Their internal edges are observed. Swapping the paths preserves every required adjacency. The lower row shows where the missing adjacencies fall in the alternative coordinates.}\label{pieces}
\end{figure}

\noindent
The input identities of the two movable paths need not be known in advance. Their lengths can be read from the unassigned components of the partial table $P$ after propagating the anchors. Appendix~\ref{choices} gives an algorithm that uses only the supplied rows and is exact with high probability in the regime below.

\section{Two obstructions to recovery}
Write $d=n/m$ for the mean gap and $k=nq$ for the expected number of omissions. Our main asymptotic regime is
\begin{equation}\label{regime}
 m\longrightarrow\infty,\quad d\longrightarrow\infty,\qquad
 \frac{k^3}{m^2}\longrightarrow\alpha,\qquad
 \frac{k^4}{mn}\longrightarrow\beta,
\end{equation}
where $\alpha,\beta$ are finite and nonnegative. For example $n=t^5$, $m=t^3$, $k=t^2$ gives $\alpha=\beta=1$.

\begin{theorem}[Optimal recovery from partial compositions]\label{recover}
For one cycle under \eqref{regime}, the best probability of unique recovery and the probability for uniform labels satisfy
\begin{equation}\label{prob}
 \sup U=\exp(-\alpha/6-\beta/6)+o(1),\qquad
 U_{\rm unif}=\exp(-\alpha-\beta/4)+o(1).
\end{equation}
Even placement attains the first limit. The supremum allows sequential selection using previous middle answers. More generally the threshold in expected omissions has order
\[
 K=\min\{m^{2/3},(mn)^{1/4}\}.
\]
For $k=o(K)$ even placement succeeds with probability tending to one. For $k/K\to\infty$ every allowed placement succeeds with probability tending to zero.
\end{theorem}

For $\alpha=\beta=1$, the two probabilities approach $71.65\%$ and $28.65\%$. The mechanisms exchange dominance near $m=n^{3/5}$. Below that scale a local obstruction appears first. Above it, matching lengths in distant gaps can destroy uniqueness before any gap has three omissions.

\subsection{The exact finite test}
Work in the true $A$ coordinates for analysis. Each omitted row $x$ cuts the edge from $A(x)$ to $QA(x)$ on the public cycle. Conditional on $A$ and all label choices these are independent edge cuts. Count the edges from one anchor to the next, including the edge leaving the first anchor and excluding the one leaving the next. If a gap has exactly two cuts, record their distance in edges along the gap.

\begin{theorem}[A test using the gaps]\label{test}
For any $n$ and at least one anchor on each cycle, recovery is unique if and only if every gap has at most two cuts and all recorded distances are distinct across the entire table.
\end{theorem}

To see why, another candidate is $A'=\sigma A$, $B'=A^{-1}\sigma^{-1}Q$. It must fix the anchors in the sense that $\sigma z=z$ there. Wherever an edge survives, $\sigma$ must take that edge to a forward edge of $Q$. An anchored path is therefore fixed. Between two cuts a free path can slide into an available interval of the same size. Three cuts in one gap allow two consecutive paths to exchange order. Two gaps with the same recorded distance allow paths to exchange locations. Appendix~\ref{finite} verifies that these moves exhaust the obstructions to uniqueness.

\paragraph{A finite exception.}
For six vertices and three anchors, the success probability for gaps $(1,2,3)$ minus that for $(2,2,2)$ is $q^3(1-q)(2q^2-1)$ by Appendix~\ref{finite}. Unequal gaps win for $1/\sqrt2<q<1$. Even spacing need not be optimal outside the sparse regime.

\section{When an ambiguity reaches the answer}
Fix $h/m\to\tau\in[0,\infty)$. Define a function $F$ for each placement, with $(u)_+=\max(u,0)$,
\[
 F_{\rm even}(s)=(1-s)_+,\qquad F_{\rm unif}(s)=e^{-s}.
\]
The following finite measure on positive weights $w$ describes the uncertain parts of a fitted rule. For bounded continuous $g$ set
\begin{equation}\label{measure}
 \int g(w)\,\nu_F(\dd w)=
 \alpha\int_0^\infty g(s)s F(s)\,\dd s
 +\frac{\beta}{2}\int_0^\infty g(2s)F(s)^2\,\dd s.
\end{equation}
A local exchange moves the full span of three cuts. A distant exchange moves two paths of equal length. The weight is the number of moved positions divided by $d$.

\paragraph{A prediction tree.}
Draw a Poisson number of weights with mean $\nu_F((0,\infty))$ and sample them independently from the normalized measure. For zero mean take the empty list. Start with one leaf of mass one and the full list. Each leaf has an independent exponential clock of rate $w$ for each weight still on its list. When one rings, split the leaf into equal halves, delete that weight on both children and start fresh independent clocks on each child. Stop at time $\tau$. Write $M_\tau$ for the largest leaf mass. A deleted weight represents a choice already resolved along that path. Future uses of the same operation must respect it.

\begin{theorem}[Prediction at depth comparable to the label count]\label{deep}
For a single cycle and either placement under \eqref{regime},
\begin{align}
 E_h&\longrightarrow 1-\E M_\tau,\label{top}\\
 V_h&\longrightarrow 1-\exp\left[-\tfrac12\int(1-e^{-\tau w})\,\nu_F(\dd w)\right].\label{quad}
\end{align}
Even placement attains the asymptotic infimum of each risk over all allowed label policies. When $\alpha+\beta>0$ the two risks vanish for $h=o(m)$ and have positive limits at every fixed $\tau>0$. As $\tau\to\infty$ \emph{after} the limit, both expressions tend to $1-\exp[-\nu_F((0,\infty))/2]$.
\end{theorem}

The contrast between recovery and prediction is visible even at the crossover $\alpha=\beta=1$. At depth $m$, the limiting quadratic losses are $0.0590$ for even labels and $0.3544$ for uniform labels. The one-step losses vanish for both. The tree in \eqref{top} matters because posterior answers need not have equal mass. A single unresolved choice can divide the candidates in half, after which only one half encounters a further choice before the query ends.

\paragraph{Why repeated use is delicate.}
The same permutation is applied at every step. A replacement by independent fresh maps could give a misleading answer when $h$ exceeds $\sqrt n$. The proof exposes a permutation without replacement. Away from the small set moved by the exchanges, two explored paths cannot enter an already used output. The exceptions at a split are few enough that the paths remain distinct with high probability. Appendix~\ref{paths} also deals with the entries already exposed by sequential selection.

\clearpage
\section{When the public map has many cycles}
Now draw $A,B$ independently and uniformly. Even with both compositions complete, rotating an unlabelled cycle of $Q$ can change the primitives. A query that enters such a cycle can have many plausible final answers.

Modify the tree of Section~4 as follows. Draw \emph{one} independent $Z\sim{\rm Exp}(1)$ for the entire tree. Conditional on $Z$, give every live leaf an additional independent exponential clock of rate $Z$. When it rings, delete that leaf and its mass. Do not redistribute lost mass. Let $M^\dagger_\tau$ be the largest mass left, or zero if none remains.

\begin{theorem}[Uniform product and missed cycles]\label{cycles}
Assume \eqref{regime}, $\log n=o(m)$ and $h/m\to\tau<\infty$. The optimal limits of $U,E_h,V_h$ for independent uniform primitives coincide with the even limits in Theorems~\ref{recover} and~\ref{deep}. Covering every cycle and balancing the gaps as in Appendix~\ref{general} achieves them whenever feasible, with an arbitrary choice otherwise.

For a uniform subset of labels, $U\to0$. Use $F=F_{\rm unif}$ in the modified tree. Then
\begin{align}
 E_h&\longrightarrow 1-\E M^\dagger_\tau,\label{killed}\\
 V_h&\longrightarrow 1-
 \frac{\exp[-\tfrac12\int(1-e^{-\tau w})\,\nu_F(\dd w)]}{1+\tau}.\label{extra}
\end{align}
With no omissions both losses converge to $\tau/(1+\tau)$.
\end{theorem}

At $h=m$ and $q=0$, uniform placement thus has limiting error $1/2$ while covering every cycle gives zero limiting error. The total size of missed cycles, divided by $d$, converges to $Z$. Deleting a branch captures the loss of \emph{concentrated} posterior mass. Paths that enter those cycles still carry probability, but their contribution to the largest atom vanishes. We prove this using two posterior draws without listing the potentially enormous group of symmetries.

\section{What label propagation discards}\label{local}
Return to one cycle. In this section placements are even or uniform, chosen independently of $A$ given $Q$. We study a learner that passes known values of $A$ along the observed edges of $P$. It stores the resulting partial permutation but discards those edges and the row mask. The learner has lost the lengths of paths it could not reach. This change in available information moves the critical omission scale.

\subsection{The information retained at a fixed time}
Let $R_Q e_z=e_{Q(z)}$ on the standard basis of $\mathbb R^n$. Give each input $x$ a column vector $S_x$. Clamp $S_{B(y)}=e_{Q(y)}$ on the annotated rows and initialize the others at zero. Take synchronous gradient steps on the free vectors, with $0<\eta<1/2$, for the energy
\begin{equation}\label{energy}
 \mathcal L(S)=\frac12\sum_{x:\ P(x)\ \mathrm{observed}}
 \|S_{P(x)}-R_QS_x\|_2^2 .
\end{equation}
This is graph label propagation with an orthogonal change of coordinates along each edge. Because $A(P(x))=Q(A(x))$, all contributions at $x$ are parallel to $e_{A(x)}$. Writing $S_x^{(t)}=a_x^{(t)}e_{A(x)}$ gives, on free vertices,
\[
 a_x^{(t+1)}=(1-\eta\deg x)a_x^{(t)}
       +\eta\sum_{u\sim x}a_u^{(t)}
\]
on the undirected observed graph, with edge multiplicities. At clamped vertices $a_x=1$. The degree is at most two, so $a_x^{(t)}>0$ exactly within distance $t$ of a clamp. This statement concerns exact arithmetic. No lower bound on the observable amplitude in floating point is intended.

Decode a nonzero vector to its index and keep a blank at each zero. Write $T_t$ for this partial permutation and $T_\infty$ for its eventual set of entries. In true coordinates the reached outputs depend only on $Q$, anchors and cuts, independently of $A$. Conditional on this geometry, the revealed entries are exactly the inverse images of those outputs under a uniform permutation. Thus conditional on $T_t$ the remaining rows are matched uniformly to the unused outputs. This remains true if we supply the geometry in output coordinates. Supplying the original observed edges or even their row mask would require a separate argument.

\begin{theorem}[A sharp bound at the first blank]\label{blank}
Let $T$ be any partial permutation on $n$ vertices with a uniform completion. Let $H_h(T)$ be the fraction of starting vertices at which evaluating $h$ steps requires a blank row, stopping at the first such row. Let $L_h(T)$ be the conditional Bayes error of a single guess, averaged over a uniform start. For every integer $h\ge1$,
\begin{equation}\label{bound}
 H_h(T)-h/n\ \le\ L_h(T)\ \le\ H_h(T).
\end{equation}
The lower bound is attained if there is at least one open chain and all open chains have at least $h$ vertices.
\end{theorem}

A single trajectory can make many turns around a completed cycle. The proof in Appendix~\ref{insertion} inserts the chain containing a proposed answer into a random order of chains and counts how many insertion points work. The correction $h/n$ follows after averaging the starting offsets.

\subsection{A second critical scale}
\begin{theorem}[Long queries from a propagated table]\label{prop}
Suppose $m,d\to\infty$, $k/\sqrt m\to c\ge0$ and $h/m\to\tau\in(0,\infty)$. For both placements, $U\to1$ and $E_h\to0$ with the original data. With the propagated table,
\begin{equation}\label{sat}
 \E L_h(T_\infty)\ \longrightarrow\
 1-\exp\left[-c^2\int_0^\infty(1-e^{-\tau z})F(z)\,\dd z\right].
\end{equation}
If also $d/\log m\to\infty$ and $t=\lfloor d(\tfrac12\log m+a)\rfloor$ for fixed real $a$, the even limit is unchanged at $T_t$. For uniform labels,
\begin{equation}\label{window}
 \E L_h(T_t)\ \longrightarrow\
 1-\exp\left[-(c+e^{-a})^2\,\frac{\tau}{1+\tau}\right].
\end{equation}
For each of these tables the one-step error vanishes. The same limits hold if a predictor simply iterates known entries and stays put at a blank.
\end{theorem}

At $c=\tau=1$ the two values in \eqref{sat} are $1-\exp[-(1/2-e^{-1})]$ and $1-e^{-1/2}$, or $12.38\%$ and $39.35\%$. Almost every original data set determines both permutations. The entire limiting gap here arises from discarding constraints. Even at $q=0$, when one anchor determines everything, taking $a=0$ and $\tau=1$ gives $0$ versus $39.35\%$ at finite propagation time.

The square in \eqref{window} separates three events. A long gap can retain a central interval unreachable from either end. A single cut can leave an unreachable interval on one side. Two cuts can disconnect an interval permanently. Their asymptotic rates are $e^{-2a}$, $2ce^{-a}$ and $c^2$. Appendix~\ref{timeproof} derives their joint law.

\paragraph{How large is the separation of scales?}
At $k\asymp\sqrt m$, every isolated interval costs the propagated table its entries. A fit using both compositions usually recovers each such interval by its length. The ratio of the global recovery scale to this first scale is
\[
  \frac{K}{\sqrt m}=\min\{m^{1/6},d^{1/4}\}\longrightarrow\infty .
\]
This distinction persists for arbitrarily large systems. It does not depend on comparing a finite training budget with convergence of the propagation algorithm.

\begin{table}[!h]
\centering\small
\caption{Limiting single-guess errors at depth $m$ in Theorem~\ref{prop}, in percent. At the finite time $a=0$ the two sources of incomplete propagation interact.}\label{regimes}
\begin{tabular}{@{}lrrr@{}}
\toprule
Information kept & Omission parameter $c$ & Even & Uniform\\\midrule
Both compositions as observed & $0$ or $1$ & 0 & 0\\
Propagated entries at $a=0$ & $0$ & 0 & 39.35\\
Propagated entries at $a=0$ & $1$ & 12.38 & 86.47\\
Propagated entries at saturation & $1$ & 12.38 & 39.35\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\section{Finite tests and a learned loop}
\subsection{Changing only the placement}
We paired the two policies on the same permutation, omitted rows and query. The teacher used $m=512$ labels for $n=32{,}768$ and $q=1/512$ on one cycle. In each of 6,000 independent worlds we enumerated all consistent rules, including unusual fits outside the limiting tree. Table~\ref{table} reports the error of a best guess, averaged over these draws.
\begin{table}[ht]
\centering\small
\caption{Estimated Bayes error in percent. Parentheses give one Monte Carlo standard error in percentage points. All depths use the same test start within a world.}\label{table}
\begin{tabular}{@{}lrrrrr@{}}\toprule
Depth &1&128&512&1,024&2,048\\\midrule
Even&0.017 (0.012)&1.75 (0.12)&5.37 (0.21)&8.17 (0.25)&10.70 (0.29)\\
Uniform&0.144 (0.035)&13.58 (0.31)&26.39 (0.40)&31.34 (0.42)&34.07 (0.44)\\\bottomrule
\end{tabular}
\end{table}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=.94cm,font=\sffamily\footnotesize]
\definecolor{rust}{HTML}{B34420}
\begin{scope}[shift={(0,0)}]
\node[anchor=west,inner sep=0pt,text=ink,font=\sffamily\small\bfseries] at (0,3.98){Probability of unique recovery (\%)};
\draw[hairline!60,thin] (0,0.0000) -- (6.08,0.0000); \node[anchor=east,text=slate] at (0,0.0000){20};
\draw[hairline!60,thin] (0,0.9771) -- (6.08,0.9771); \node[anchor=east,text=slate] at (0,0.9771){40};
\draw[hairline!60,thin] (0,1.9543) -- (6.08,1.9543); \node[anchor=east,text=slate] at (0,1.9543){60};
\draw[hairline!60,thin] (0,2.9314) -- (6.08,2.9314); \node[anchor=east,text=slate] at (0,2.9314){80};
\node[anchor=north,text=slate] at (0.1400,0){5};
\node[anchor=north,text=slate] at (0.7844,0){8};
\node[anchor=north,text=slate] at (1.6437,0){12};
\node[anchor=north,text=slate] at (2.5030,0){16};
\node[anchor=north,text=slate] at (4.2215,0){24};
\node[anchor=north,text=slate] at (5.9400,0){32};
\node[text=slate] at (3.04,-.65){Scale parameter $t$};
\draw[accent,dashed,line width=.65pt] (0,2.5236) -- (6.08,2.5236);
\draw[accent,line width=1.1pt] (0.1400,2.9383) -- (0.7844,2.7687) -- (1.6437,2.6570) -- (2.5030,2.6803) -- (4.2215,2.6139) -- (5.9400,2.5137);
\draw[accent,line width=.7pt] (0.1400,2.9001) -- (0.1400,2.9765);
\fill[accent] (0.1400,2.9383) circle[radius=1.6pt];
\draw[accent,line width=.7pt] (0.7844,2.7282) -- (0.7844,2.8092);
\fill[accent] (0.7844,2.7687) circle[radius=1.6pt];
\draw[accent,line width=.7pt] (1.6437,2.6030) -- (1.6437,2.7110);
\fill[accent] (1.6437,2.6570) circle[radius=1.6pt];
\draw[accent,line width=.7pt] (2.5030,2.6216) -- (2.5030,2.7391);
\fill[accent] (2.5030,2.6803) circle[radius=1.6pt];
\draw[accent,line width=.7pt] (4.2215,2.5367) -- (4.2215,2.6910);
\fill[accent] (4.2215,2.6139) circle[radius=1.6pt];
\draw[accent,line width=.7pt] (5.9400,2.4170) -- (5.9400,2.6104);
\fill[accent] (5.9400,2.5137) circle[radius=1.6pt];
\draw[rust,dashed,line width=.65pt] (0,0.4226) -- (6.08,0.4226);
\draw[rust,line width=1.1pt] (0.1400,1.6084) -- (0.7844,1.1540) -- (1.6437,0.9657) -- (2.5030,0.8228) -- (4.2215,0.6824) -- (5.9400,0.5985);
\draw[rust,line width=.7pt] (0.1400,1.5606) -- (0.1400,1.6562);
\fill[rust] (0.1400,1.6084) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\draw[rust,line width=.7pt] (0.7844,1.1065) -- (0.7844,1.2015);
\fill[rust] (0.7844,1.1540) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\draw[rust,line width=.7pt] (1.6437,0.9052) -- (1.6437,1.0262);
\fill[rust] (1.6437,0.9657) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\draw[rust,line width=.7pt] (2.5030,0.7574) -- (2.5030,0.8881);
\fill[rust] (2.5030,0.8228) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\draw[rust,line width=.7pt] (4.2215,0.5996) -- (4.2215,0.7652);
\fill[rust] (4.2215,0.6824) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\draw[rust,line width=.7pt] (5.9400,0.4984) -- (5.9400,0.6986);
\fill[rust] (5.9400,0.5985) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\end{scope}
\begin{scope}[shift={(7.46,0)}]
\node[anchor=west,inner sep=0pt,text=ink,font=\sffamily\small\bfseries] at (0,3.98){Best-guess error (\%)};
\draw[hairline!60,thin] (0,0.0000) -- (6.08,0.0000); \node[anchor=east,text=slate] at (0,0.0000){0};
\draw[hairline!60,thin] (0,0.8550) -- (6.08,0.8550); \node[anchor=east,text=slate] at (0,0.8550){10};
\draw[hairline!60,thin] (0,1.7100) -- (6.08,1.7100); \node[anchor=east,text=slate] at (0,1.7100){20};
\draw[hairline!60,thin] (0,2.5650) -- (6.08,2.5650); \node[anchor=east,text=slate] at (0,2.5650){30};
\draw[hairline!60,thin] (0,3.4200) -- (6.08,3.4200); \node[anchor=east,text=slate] at (0,3.4200){40};
\node[anchor=north,text=slate] at (0.0729,0){};
\node[anchor=north,text=slate] at (0.4375,0){128};
\node[anchor=north,text=slate] at (1.5400,0){512};
\node[anchor=north,text=slate] at (3.0100,0){1,024};
\node[anchor=north,text=slate] at (5.9500,0){2,048};
\node[text=slate] at (3.04,-.65){Depth $h$ at $m=512$};
\draw[accent,line width=1.1pt] (0.0729,0.0014) -- (0.4375,0.1494) -- (1.5400,0.4595) -- (3.0100,0.6988) -- (5.9500,0.9146);
\draw[accent,line width=.7pt] (0.0729,-0.0005) -- (0.0729,0.0034);
\fill[accent] (0.0729,0.0014) circle[radius=1.6pt];
\draw[accent,line width=.7pt] (0.4375,0.1292) -- (0.4375,0.1696);
\fill[accent] (0.4375,0.1494) circle[radius=1.6pt];
\draw[accent,line width=.7pt] (1.5400,0.4249) -- (1.5400,0.4942);
\fill[accent] (1.5400,0.4595) circle[radius=1.6pt];
\draw[accent,line width=.7pt] (3.0100,0.6568) -- (3.0100,0.7408);
\fill[accent] (3.0100,0.6988) circle[radius=1.6pt];
\draw[accent,line width=.7pt] (5.9500,0.8666) -- (5.9500,0.9625);
\fill[accent] (5.9500,0.9146) circle[radius=1.6pt];
\draw[rust,line width=1.1pt] (0.0729,0.0123) -- (0.4375,1.1609) -- (1.5400,2.2565) -- (3.0100,2.6794) -- (5.9500,2.9132);
\draw[rust,line width=.7pt] (0.0729,0.0065) -- (0.0729,0.0182);
\fill[rust] (0.0729,0.0123) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\draw[rust,line width=.7pt] (0.4375,1.1089) -- (0.4375,1.2130);
\fill[rust] (0.4375,1.1609) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\draw[rust,line width=.7pt] (1.5400,2.1901) -- (1.5400,2.3229);
\fill[rust] (1.5400,2.2565) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\draw[rust,line width=.7pt] (3.0100,2.6087) -- (3.0100,2.7501);
\fill[rust] (3.0100,2.6794) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\draw[rust,line width=.7pt] (5.9500,2.8401) -- (5.9500,2.9863);
\fill[rust] (5.9500,2.9132) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\end{scope}
\fill[accent] (4.72,-1.15) circle[radius=1.6pt];
\node[anchor=west,text=ink] at (4.84,-1.15) {Even spacing};
\fill[rust] (7.2,-1.15) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);
\node[anchor=west,text=ink] at (7.32,-1.15){Uniform subset};
\end{tikzpicture}
\caption{One cycle at the crossover $n=t^5$, $m=t^3$, $q=t^{-3}$. Points show Monte Carlo means with vertical bars of $\pm1.96$ standard errors, sometimes smaller than the markers. Lines connect estimates. Dashed lines at left give the recovery limits. At right $t=8$, with the first point at depth one.}\label{figure}
\end{figure}

\paragraph{Finite-size discrepancy.}
At depth 512 the paired increase in best-guess error was $21.02$ percentage points (standard error $0.40$). The uniform quadratic loss was $0.2775$ (standard error $0.0042$), below the limit $0.3544$. Recovery was easier than the limit predicts. At $t=8$, $43.75\%$ of uniform worlds in the depth study were unique. Even at $t=32$ the separate recovery experiment gave $32.25\%$ versus the limiting $28.65\%$.

\needspace{7\baselineskip}
\paragraph{A separate check of repeated use.}
We prescribed two disjoint uncertain pieces instead of generating them by cuts. Each moves $d$ out of $md$ positions. At depth $m$ the limiting tree gives best-guess error $0.4836$. Reusing one permutation with $m=1{,}024$ and $d=128$ gave $0.4850$ (standard error $0.0034$). This isolates the path argument from the approximation for the number of pieces. Appendix~\ref{protocol} gives the protocol and a separate test of unseen cycles.

\needspace{11\baselineskip}
\subsection{Propagation and the full observation}
At $m=d=h=4{,}096$, with $c=1$ and $a=0$, the estimated mean fractions requiring a blank are $0.1200$ (even) and $0.8466$ (uniform). After saturation they are $0.1200$ and $0.3667$. Each mean differs from the corresponding expected best-guess error by at most $1/4096$ by Theorem~\ref{blank}, apart from sampling error. The standard errors here range from $0.0050$ to $0.0097$. The finite-time uniform limit is $1-e^{-2}=0.8647$. A large placement effect by itself therefore gives little guidance about which information the learner used.

\subsection{A negative test with a shared transformer}\label{neural}
Does the full-data advantage transfer to a learned loop? We trained a small causal transformer on the two composition orders, with $64$ entities, $16$ annotations, and one shared block per step. The native prediction reads the current token after the corresponding number of loops. A second readout, called reset, repeatedly calls the learned one-step argmax on a fresh input. It intervenes on both context and representation.

The primary comparison used only observed targets. A diagnostic gave the model all atomic targets from the first feasible completion found by an external solver. Both used the same original two-step losses. We computed the conditional error of each prediction from the full posterior for its arm and averaged over all starts. Appendix~\ref{protocol} specifies the controls and criteria. Sample A has 96 worlds with $q=7/64$. After examining A, we reduced $q$ to $5/64$ in a separate follow-up B with 128 fresh worlds.

\begin{table}[ht]
\centering\small
\caption{Paired tests. Entries are percentages, even followed by uniform. The last column gives the native error difference (uniform minus even) in percentage points with a paired $95\%$ interval. The second sample used only the solver diagnostic.}\label{neurotab}
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Sample and targets & One step & Bayes, 16 & Native, 16 & Native difference, 16\\\midrule
A, observed & 74.78 / 74.76 & 6.474 / 18.364 & 98.46 / 98.37 & $-0.086\ [-0.435,0.263]$\\
A, solver & 0.68 / 3.13 & 6.474 / 18.364 & 98.55 / 98.35 & $-0.204\ [-0.383,-0.024]$\\
B, solver & 0.23 / 1.21 & 1.900 / 8.725 & 98.19 / 98.19 & $0.006\ [-0.099,0.110]$\\
\bottomrule
\end{tabular}
\end{table}

The primary models did poorly even at one step. The solver diagnostic in sample A missed the one-step equivalence criterion. In sample B it passed, yet the native error difference was nearly zero against a Bayes difference of $6.83$ points $[3.89,9.76]$. With reset the errors were $2.02\%$ and $9.00\%$, a difference of $6.98$ points $[3.90,10.06]$. Every decoded one-step $A$ in this follow-up equalled the solver's choice. Thus the positive reset result is explained by the solver and discrete iteration. There was no evidence of unaided transfer under this protocol.

Even full atomic supervision gave perfect one-step predictions and $98.54\%$ native error at depth 16. The repeated command $AA$ itself was absent in training. Failure already at depth two under full supervision makes these results unsuitable for estimating an accumulation rate over long chains. They also leave open whether a different training schedule would learn reusable states.

\clearpage
\section{Relation to earlier work and scope}
\subsection{Related work}
\paragraph{Which intermediate answers?}
\citet{wang} study repeated use of learned operations in looped transformers. Their Figure~2 includes all 10,000 atomic facts for 500 entities and 20 relations. A lack of identification of those atomic facts cannot explain their execution errors. \citet{ramesh} study intermediate outputs in synthetic compositions, and \citet{pruthi} distinguish module coverage from equivalence of commands. \citet{easy} study learnability of interleaved permutations under different training distributions. \citet{cot} measure the discriminative information of reasoning traces. Our loss depends on the posterior for a \emph{different} command from the two observed compositions.

\citet[Sections~3 and 5]{where} vary which two steps of an eight-step program receive intermediate labels. Both operation tables are inputs to each contextual example. Moving a supplied-state boundary reverses which label helps. Their fixed-weight feedback interventions and single-step experiments already separate learning a transition from reusing it. We treat our native and reset results in Section~\ref{neural} as diagnostics.

There is also a mathematical connection. \citet[Appendix~C, Eq.~(11)]{where} observe that complete powers $f^r,f^s$ of a single permutation determine $f$ for coprime $r,s$ by B\'ezout's identity. Here two hidden permutations are shared across examples. We observe $AB$ and part of $BA$, and choose \emph{which rows} receive the one available intermediate label. The remaining ambiguity is governed by a partially observed conjugacy. Our question is how the choice of rows affects the posterior law of $A^h(x)$.

\paragraph{Blocks, distances and cycles.}
The edge condition in Appendix~\ref{finite} is a prescribed-break version of the block description of permutations that almost commute \citep[Theorem~1 and Corollary~1]{moreno}. We fix anchors and allow a potential break to preserve the edge. Seeded graph matching also uses known correspondences to identify a hidden bijection \citep{ly}, here between a directed cycle system and a partial one. \citet{klykova} derives a Poisson limit for pairs of equal successive spacings of independent discrete uniform points. Our collision law counts a restricted set of spacings and couples their lengths to a second process of local exchanges. \citet{ccp} gives the exact law of the total length of cycles meeting a prescribed set. We use its complement and analyze the distribution of terminal answers when different fits share the same permutation along a trajectory.

\paragraph{Spacing and propagation.}
Equal spacing on a cycle is also optimal for certain noisy consensus objectives \citep[Theorem~2]{lead}. Our comparison is for Bayes risks with a mask sampled after label selection. The gradient update in Section~\ref{local} is related to harmonic label propagation \citep{zhu} and orthogonal transport on graphs \citep{singer}. For $q=0$ the blank count is exactly the vacancy statistic $\sum_i(D_i-(2t+1))_+$ of discrete circle coverage. Its distribution and limits belong to classical spacing theory \citep{holst,huillet,vacancy}. We use this special case as a baseline. The mixed term in \eqref{window} comes from a cut near one end of a long gap. Theorem~\ref{blank} converts uncovered mass into a prediction guarantee for a repeated map.

\needspace{18\baselineskip}
\subsection{Interpreting a measured placement effect}
Let $R_h$ denote a learner's mean error on its own record, and let $\Delta$ compare uniform with even placement. There is an exact accounting identity
\[
  \Delta R_h=\Delta E_h+\Delta(R_h-E_h).
\]
Each arm has nonnegative excess over its own Bayes risk, but the excess \emph{difference} can have either sign. In sample A at depth 16, the primary errors exceed their respective Bayes risks by $91.98$ and $80.01$ percentage points (even and uniform). Their difference almost cancels the $11.89$-point Bayes advantage. Conversely, in Theorem~\ref{prop} the limiting full-data advantage is zero and the excess difference alone accounts for the placement effect.

These comparisons show why a ratio of Bayes risk to model error cannot by itself measure how much a training intervention would help. The solver diagnostic isolates a sufficient route to transfer. If the decoded map agrees with a feasible fit except on $o(1/h)$ of inputs, and the native output agrees with iterating that map with probability tending to one, then the native learner inherits that fit's risk up to $o(1)$ (Appendix~\ref{protocol}). The full-supervision control violates the second requirement despite satisfying the first exactly.

\paragraph{Limitations.}
One full composition, bijectivity and the timing of the mask are essential to our proofs. A teacher that sees the reverse mask before selecting labels has a different decision problem. We treat noiseless records and fixed scaled depths. At any finite $n$, depth $n!$ makes every candidate power the identity. Nothing here guarantees monotonicity at unrestricted depths, or predicts the training dynamics of a transformer from its one-step accuracy.

\needspace{7\baselineskip}
\paragraph{Computation and AI use.}
All simulations and training used synthetic data. OpenAI's ChatGPT and Codex were used throughout the research, including formulation, proof development and checking, literature searches, programming, execution of numerical experiments and preparation of this manuscript. The present version was assembled with a GPT-6-based assistant. The checks are internal and do not constitute independent peer review or formal verification.

\clearpage
\renewcommand{\bibfont}{\fontsize{9.4}{11.6}\selectfont}
\setlength{\bibsep}{5pt}

\clearpage
\appendix
\linespread{1.055}\selectfont
\section{From observations to intervals}\label{finite}
Fix the random seed of the label policy. A candidate agreeing on all revealed values reproduces the same transcript by induction over requests. Its likelihood for the mask is constant. Thus the posterior is uniform on the consistent pairs. The same holds for a private seed by integrating the common probability of choosing the observed rows. Before masking, conditional on the transcript, $A$ is a uniform completion of the known inverse entries.

For $A'=\sigma A$, the first table forces $B'=A^{-1}\sigma^{-1}Q$. Since $B'(y)=B(y)$ precisely when $\sigma Q(y)=Q(y)$, $\sigma$ fixes every anchor. The second table gives $P=A^{-1}QA$. Equality at an observed $x$ is exactly
\begin{equation}\label{edge}
 \sigma Q(z)=Q\sigma(z),\qquad z=A(x).
\end{equation}
The cut set in these coordinates is independent of the full $A$ even after selection, since a permutation of independent identically distributed mask bits preserves their joint law. This fact will allow us to expose the unknown entries of $A$ only when a query needs them. The coordinates used to prove the result need not be known to the learner.

If every cycle is anchored, propagate fixed positions along surviving edges in either direction by \eqref{edge}. Between successive anchors at distance $D_i$, number edges from $0$ to $D_i-1$. For cut indices $j_1<\cdots<j_b$, exactly the positions after $j_1$ through $j_b$ remain outside anchored paths if $b\ge2$. Call this interval a slot. Its pieces are forward paths of lengths $j_{a+1}-j_a$ measured in vertices. For $b\le1$ there is no slot. With a single anchor on a cycle the two copies of that anchor denote the same vertex.

Any fitting $\sigma$ sends each piece to consecutive positions in a slot and uses all slots, since fixed positions cannot be occupied twice. Conversely any such packing, using each distinct piece once and respecting its internal order, satisfies \eqref{edge}. Two pieces in a slot can exchange order, and equal lengths in separate one-piece slots can be exchanged. If each slot contains just one piece and sizes are distinct, the equality of the numbers of pieces and slots forces the original packing. This proves Theorem~\ref{test}. The example in Section~3 can be checked by multiplying
\[
 1+D_i z+z^2\sum_{\ell=1}^{D_i-1}(D_i-\ell)u_\ell
\]
over gaps, discarding terms divisible by any $u_\ell^2$, then evaluating all $u_\ell$ at one. For $(2,2,2)$ and $(1,2,3)$ the coefficient lists in ascending powers of $z$ are respectively
\[
 (1,6,15,20,12,0,0)\quad\text{and}\quad(1,6,15,19,10,1,0).
\]
Take $z=q/(1-q)$ and multiply by $(1-q)^n$ to get the probability for $q<1$.

\section{The surviving choices}\label{choices}
We give a more general statement for an array of gaps. Keep the original scales $m,d,k$ even if extra anchors have been added. Suppose the number of gaps is $O(m)$, put $x_i=D_i/d$, and assume
\begin{equation}\label{array}
 m^{-1}\sum_i x_i^4=O(1),\qquad
 F_n(s)=m^{-1}\sum_i(x_i-s)_+\longrightarrow F(s)
 \quad(s\ge0).
\end{equation}
We allow the covered cycles to omit $o(n)$ vertices and restrict the packing to those cycles for now. Write $r=qd=k/m$. Then $mr^3\to\alpha$, $m^2r^4/d\to\beta$, and $\max_i rx_i=o(1)$ by the fourth moment bound.

\subsection{Two point processes}
With probability tending to one no gap has four or more cuts, by the bound $\sum_i (qD_i)^4/24=O(mr^4)=o(1)$. For exactly three cuts in gap $i$ and span $\ell$ the probability is
\[
 a_{i\ell}=(D_i-\ell)_+(\ell-1)q^3(1-q)^{D_i-3},\qquad \ell\ge1,
\]
with zero understood for an impossible count. Give this event weight $\ell/d$. For two cuts at distance $\ell$ use
\[
 b_{i\ell}=(D_i-\ell)_+q^2(1-q)^{D_i-2}.
\]
A matching pair of such events at distinct gaps receives weight $2\ell/d$. For continuous bounded $g$ the two expected weighted sums converge to the two terms in \eqref{measure}.
\begin{align*}
 \sum_{i,\ell}g(\ell/d)a_{i\ell}
 &\longrightarrow\alpha\int g(s)s F(s)\,\dd s,\\
 \sum_{i<j,\ell}g(2\ell/d)b_{i\ell}b_{j\ell}
 &\longrightarrow\tfrac{\beta}{2}\int g(2s)F(s)^2\,\dd s.
\end{align*}
Indeed the powers of $1-q$ are uniformly $1+o(1)$ on possible events. For the second sum square the aggregate $q^2md F_n(\ell/d)$ and remove the diagonal, of total order $q^4\sum_i D_i^3=O(mr^4/d)$. The first sum has an error $O(mr^3/d)$ from replacing $\ell-1$ by $\ell$. On compact sets the functions $F_n$ are uniformly Lipschitz and converge uniformly. For $s\ge1$ they are bounded by $C/s^3$, giving summable integral tails for both Riemann sums.

We detail why the limits are independent Poisson processes. Put $B_\ell=\sum_i b_{i\ell}$. Then
\[
 \max_\ell B_\ell=O(mr^2/d)=O(d^{-1/2}),\qquad
 \sum_\ell B_\ell^2=O(1).
\]
Use joint factorial moments of counts in finitely many disjoint weight intervals, keeping the two types separate. Disjoint gap indices contribute products by independence. Dropping the distinct-index constraint from these products costs $o(1)$ at any fixed order. Indeed the total expected count is bounded and the largest incidence sum at one gap is at most
\[
 \max_i\Big(\sum_\ell a_{i\ell}+\sum_\ell b_{i\ell}B_\ell\Big)
 \le C\max_i\big((rx_i)^3+(rx_i)^2\max_\ell B_\ell\big)=o(1).
\]
For actual overlapping events a three-cut gap cannot also be a two-cut gap. Distinct matching pairs sharing gaps form connected components. A component on $j\ge3$ gaps requires a common length, and its summed probability is at most $\sum_\ell B_\ell^j=o(1)$. Repetitions of the identical event are excluded by factorial moments. At fixed order there are finitely many overlap patterns, with other components contributing bounded factors. Thus the factorial moments converge to the independent Poisson ones, which determine their law. Tight total counts and the tail estimates above give convergence of the list of weights, including its size.

\subsection{No hidden repackings}
The point process counts observable obstructions in the true coordinates. Prediction requires the entire set of fits. We now show that, with probability tending to one, each obstruction gives exactly one independent binary choice.

Call slots from three cuts double slots, and those from two cuts single slots. The number of double slots is tight. No three single slots have the same size with high probability by $\sum B_\ell^3=o(1)$. No single piece has the length of a double slot or either of its two pieces with high probability. Sum over each possible marked triple and use the bound $3\max_\ell B_\ell$ for all other gaps.

For clarity, accidental equalities among double slots can also be excluded. Restrict their number to a fixed bound and their containing gaps to $D_i\ge\epsilon d$. The expected number discarded by the latter restriction is $O(mr^3\epsilon^3)$. Conditional on the indices of gaps with three cuts, their ordered cut triples are independent uniform subsets. Each pair of internal lengths has point probabilities at most $C/D_i^2$ since there are at most $D_i$ translations of the triple. Any nontrivial linear equality of the lengths with fixed coefficients has probability $O(1/(\epsilon d))$, by fixing all other pairs and counting lattice points on a line in the remaining square. Exclude any equality between a constituent piece and the entire length of another double slot. Also exclude all coincidences identifying a sum of two different pieces with a double slot other than its defining pair. Remove the restrictions by tightness and then $\epsilon\downarrow0$.

Every double slot must now take at least two pieces. Counting pieces forces exactly two there and one in each single slot. The single slots consume precisely the original single pieces, up to exchanges of equal lengths. The double slots take their defining pairs in either order. The resulting candidates have the form
\begin{equation}\label{family}
 A_\eta=\left(\prod_{j=1}^J\sigma_j^{\eta_j}\right)A,\qquad
 \eta\in\{0,1\}^J .
\end{equation}
The $\sigma_j$ have disjoint supports. A double slot rotates by one piece length, moving every position. An exchange of equal lengths moves both pieces. Neither requires that the rotation have order two. The posterior weights of all $2^J$ candidates are equal. The support sizes divided by $d$ are exactly the weights just analyzed.

\subsection{Computing the posterior from observed rows}
Here is an implementable consequence for the anchored arrays in Appendix~\ref{choices}. With probability tending to one the full list and both optimal predictions can be computed in polynomial time in $n$ and $h$. The algorithm may give an incomplete answer outside this event. It does not use the true cut coordinates.

Begin with $A(B(y))=Q(y)$ on annotated rows. On every observed arrow $x\mapsto P(x)$ propagate a known value of $A$ in either direction by $A(P(x))=Q(A(x))$. The reverse table is a partial injection, so the remaining unassigned input components are paths. A complete unassigned cycle would imply an unanchored cycle of $Q$. Read off the lengths of those paths, and identify the unused intervals on $Q$ by removing the outputs already assigned. These lists are exactly the pieces and slots up to the coordinate identification by the unknown true map.

First match every slot having a path of exactly its length. For a length occurring twice on each side, retain both bijections. On the high-probability event of Appendix~\ref{choices}, these are exactly the single slots and their paths. Next for each remaining slot find the unique unordered pair of remaining paths with lengths adding to its size. Keep both orders of the pair. Return a default prediction if any required counts fail, any pair is not unique, or the number of fits would exceed $n$. On the good event the number of fits is $2^J$ with $J$ tight, so this last cutoff also fails with vanishing probability. Elementary scans and evaluation of the surviving fits take polynomial time. Both losses are bounded for the forecasts used here, so the excess risk vanishes. This conclusion covers the one-cycle even and uniform designs and the cycle-covering construction. It imposes no efficiency requirement on exhaustive enumeration for arbitrary inputs.

As a check, we supplied only the two training tables and selected middle answers to this procedure. In 300 paired worlds at $t=8$ (seed 11698) it returned the full list in 289 even and 256 uniform cases and fell back in the remaining 11 and 44. Every returned map was tested on all observed rows and the list size checked against exhaustive packing. These finite fallback rates are a reason to use the full enumeration for Table~\ref{table}.
\section{Exploring a long query}\label{paths}
We prove the tree limit for \eqref{family}. In the calculation we condition on the label transcript and the cuts in true coordinates, \emph{without} conditioning on the values of the partial reverse table. For each draw of the remaining entries of $A$ that table is generated anew. Its posterior risks are evaluated from the full list \eqref{family} for that draw. Thus the conditional uniformity of the unexplored bijection is used in averaging the risks, never as the posterior after seeing both tables.

\subsection{Exposed arrows}
Let $H$ be the set of anchored outputs of $A$, of size $O(m)$. The known arrows $A^{-1}(z)\to z$ for $z\in H$ form chains and possibly closed cycles. Every vertex outside $H$ starts one chain, possibly of length zero, followed up to its last known arrow. The terminals of these chains have unknown outgoing arrows. Each has a uniformly assigned image among the vertices outside $H$, without replacement. Contracting each chain to its initial vertex gives a uniform permutation on $N=n-|H|$ starts. Any closed cycle of known arrows lies entirely in $H$. The alternatives in \eqref{family} apply exactly their indicated output permutations after the contracted map, as their supports avoid $H$.

The uniform query starts outside $H$ except with probability $O(m/n)$. For any fixed candidate permutation and a uniform input, the expected number of visits to $H$ over $h$ steps is $h|H|/n$. Restrict temporarily to bounded $J$ and total weight. With probability tending to one the difference between physical and contracted time up to depth $h$ is $o(m)$ simultaneously for all candidates, by Markov's inequality and a union bound. This statement concerns a random input and does not require the teacher's revealed arrows to be uniformly spread.

\subsection{Exposure without a birthday restriction}
First run for exactly $h$ contracted steps. Keep paths together until their outputs differ. When a new input is visited, expose its raw image under the uniform contracted permutation. If the image belongs to the support of an as yet undecided $\sigma_j$, create two branches, one taking the image and the other taking its translate. The remaining bit assignments have equal mass on the two branches. If the bit is already decided on this path, use its prescribed translation or the identity. Repeat until depth $h$.

Here are explicit bounds on unwanted intersections. For bounded $J$ there are at most $2^Jh=O(m)$ exposures. Stop at any revisit other than a shared prefix. At each new input the raw output is uniform over the remaining targets. The expected number of raw hits on the union of supports is $O(m d/n)=O(1)$. Stop also after $K_0$ hits, an event of probability at most $C/K_0$. An output outside the supports cannot repeat any previously generated output, since all outside outputs are raw and the map is injective. It can hit the initial vertex. Inside the supports there are at most $2K_0$ previous generated vertices there, plus possibly the initial vertex. Each has at most two possible raw preimages under the current identity or translated action. Hence the probability of any unintended revisit is bounded by
\[
 C/K_0+O((1+K_0)m/(N-O(m))).
\]
Send $n$ and then $K_0$ to infinity. In particular no condition $m^2/n\to0$ was used. This step is important at the crossover $m=n^{3/5}$.

Conditional on a history before these exceptions, the probability of hitting support $j$ on the next exposure is
\[
 \frac{|\supp\sigma_j|+O(K_0)}{N-O(m)}
 =\frac{w_j+o(1)}{m}
\]
when $|\supp\sigma_j|/d\to w_j$. The error is uniform for fixed caps. Couple each draw of a support index or no support to independent categorical draws with probabilities $w_j/m$. Summing the $o(1/m)$ conditional discrepancies over $O(m)$ exposures gives $o(1)$ before stopping. The independent draws can be assigned from separate streams for each possible branch. For remaining index set $I$, the probability of no split in $\lfloor ms\rfloor$ trials tends to $\exp(-s\sum_{j\in I}w_j)$, with splitting index proportional to its weight when the sum is positive. Repeating at most $2^J-1$ splits yields the stated tree.

Return to physical time. Except with vanishing probability all candidates have taken between $h-\epsilon m$ and $h$ contracted steps, truncated below at zero. The probability of a split in this last window is $O(\epsilon)+o(1)$ at fixed caps. Branches never separated have identical physical paths up to their split, including the same delays. Branches already separated cannot meet inside known chains, since those chains have disjoint starts and the contracted exploration has no unintended intersections. This proves the same leaf masses at physical depth after sending $\epsilon$ to zero. The arguments apply to any converging bounded list of weights, including zero weights. Tightness permits removal of all caps by truncation. This proves \eqref{top} for arrays satisfying \eqref{array}.

\subsection{Two posterior draws}
For two independent uniform assignments of bits, each bit differs with probability $1/2$ independently. Conditional on the differing set $I$, their common path splits at rate $\sum_{j\in I}w_j$. Encounters with agreeing bits cannot separate them. Their limiting agreement probability averaged over the bits is
\[
 \prod_{j=1}^J\frac{1+e^{-\tau w_j}}{2}.
\]
Conditioning on the Poisson count and summing its series gives \eqref{quad}. Equivalently for a single alternative $\sigma A$ against $A$ with support size $s$, the probability of avoiding that support in the first $h$ raw images in the contracted model differs from $(N-s)_{\underline h}/(N)_{\underline h}$ by at most $h/N$, the probability of returning to the start in a uniform permutation. Here the falling factorial counts sampling without replacement. For $s=O(d)$ this ratio is $\exp(-hs/N+o(1))$ by expanding its logarithm. The preceding no-revisit bound rules out a nonvanishing probability of rejoining. This gives another derivation of the quadratic expression.

All positive weights eventually split on every branch as $\tau\to\infty$ for the finite limiting tree. Each leaf then has mass $2^{-J}$. Bounded convergence gives the large-$\tau$ assertion. Positivity at fixed $\tau>0$ when the intensity is nonzero follows from the quadratic formula and \eqref{risk}.

\section{Optimality over sequential label policies}\label{design}
For arrays satisfying \eqref{array} the preceding arguments give
\[
 U\to e^{-\nu_F((0,\infty))}
\]
when every cycle is anchored, along with the two prediction formulas. We first record a monotonicity needed for the latter.

\paragraph{Additional weights.}
If one intensity dominates another as a measure, generate its list by adding an independent Poisson list of the difference. More weights can only increase the limiting risks. This follows immediately for quadratic risk. For a best guess, reveal to the predictor the values of all additional bits for the random assignment being predicted. For each fixed setting of those bits, prune the tree at their splits, keeping only the specified child and passing it the full parent mass. The resulting tree has the law without those weights. Indeed, while such a split restarts other clocks, their remaining times were independent exponentials by memorylessness. Conditional on the original tree the expected best success after revealing the extra bits is at least the best success without them, by convexity of the maximum. Averaging proves the claim. This argument compares expected success and does not assume a pathwise ordering of the largest leaf.

\paragraph{Regular and irregular designs.}
For even placement $F_n(s)\to(1-s)_+$. For $m$ arbitrary gaps summing to $n$,
\[
 F_n(s)\ge(1-s)_+
\]
by summing positive parts. Hence \eqref{measure} and monotonicity imply optimality for regular arrays. To cover irregular designs, fix $K_0>1$ and give a learner extra labels, dividing each long gap into lengths at most $\lceil K_0d\rceil$. At most $m/K_0$ additional labels are needed, since a gap of length $D$ needs at most $D/\lceil K_0d\rceil$ extra anchors. The new learner can ignore them. More observations cannot turn a unique fit into multiple fits and cannot increase Bayes risk.

The subdivided arrays have bounded normalized lengths. Every subsequence has a further subsequence on which $F_n$ converges uniformly on compact sets by boundedness and equicontinuity. Every limit satisfies
\[
 F(s)\ge [1-(1+1/K_0)s]_+ .
\]
This holds also with $o(m)$ further anchors. All conclusions apply uniformly over transcripts in this bounded class. Otherwise choose a violating sequence of transcripts and extract the same converging subsequence. Conditional on each transcript the mask is independent and the remaining map is a uniform completion, as required in Appendices~\ref{choices} and~\ref{paths}. Integrating gives the bounds for randomized or sequential label selection. Finally send $K_0\to\infty$. The lower intensities converge to the even intensity in total variation, so the Poisson lists can be coupled to agree with probability tending to one. This proves optimality without regularity assumptions on the competing designs.

\paragraph{Uniform labels on a single cycle.}
Choose a uniformly distinguished anchor. The ordered positive gap lengths are uniform over compositions of $n$ into $m$ positive parts, since the distinguished position and the gap vector specify the marked subset bijectively. For any fixed number of specified distinct gaps and nonnegative integers $a_i$, putting $s=\sum a_i$ gives
\[
 \Prob(D_i>a_i\text{ for all specified }i)
 =\binom{n-s-1}{m-1}\Big/\binom{n-1}{m-1}.
\]
Take infeasible counts as zero. For $a_i=\lfloor t_i d\rfloor$ this tends to $\exp(-\sum t_i)$ by the product formula. It is bounded by $\exp[-s(m-1)/(n-1)]$. Thus the scaled gaps have uniformly bounded moments of each fixed order and converge jointly in finite lists to independent mean-one exponentials. Exchangeability and the two-gap limit give convergence in probability of empirical fourth moments and of $F_n(s)$ to $e^{-s}$ for each $s$ by a variance calculation. A countable dense set and the Lipschitz bound suffice. Conditioning and subsequence extraction give the stated limits. Integrating \eqref{measure} gives masses $\alpha/6+\beta/6$ and $\alpha+\beta/4$ respectively.

\paragraph{Outside the window.}
The subcritical case sets both limits to zero. For $k/K\to\infty$, first compare to $k'=CK$ with fixed $C>0$, using coupled masks. Extra omissions cannot restore uniqueness. Along any subsequence the two ratios for $k'$ have a converging subsubsequence, one equal in the limit to $C^3$ or $C^4$. The optimal success is bounded above in the limit by $\exp[-\min(C^3,C^4)/6]$. Sending $C\to\infty$ proves the second threshold assertion.

\section{Unseen cycles and the random product}\label{general}
For a uniform $Q$ the expected number of cycles is $\sum_{j\le n}1/j$, by counting ordered cycles of each length. Thus their number $b$ is $o(m)$ in probability under the stated hypothesis. For the upper bound on achievable recovery and the lower bounds on risk, add one anchor to each neglected cycle and repeat Appendix~\ref{design}. Conversely, when $b<m$, on a cycle of length $l$ use $\lceil l(m-b)/n\rceil$ approximately evenly spaced anchors. This needs at most $m$ in total, so add any unused labels. All gaps are at most $n/(m-b)+1$. With mean $d$, their scaled absolute deviations from one average to $o(1)$ when $b/m\to0$. This gives the even limits. On exceptional instances one may select arbitrarily.

\subsection{How many positions have no anchor on their cycle?}
Fix the uniform subset, independently of $Q$. Delete the nonanchors from anchored cycles to get a permutation of the anchors. After each anchor there is an ordered list of $L_i$ nonanchors before the next anchor. Let $U_0$ count the remaining vertices, belonging to wholly unanchored cycles. For every nonnegative vector
\[
 L_1+\cdots+L_m+U_0=n-m
\]
there are $m!(n-m)!$ permutations. Choose the anchor permutation, distribute ordered lists from the nonanchors, then permute the residual set arbitrarily. Thus the vector is a uniform weak composition. Summing over the other parts yields
\[
 \Prob(U_0=u)=\binom{n-u-1}{m-1}\Big/\binom nm,\qquad
 \E U_0=(n-m)/(m+1),
\]
for $0\le u\le n-m$. In particular the probability of covering every cycle is $m/n$. These formulas are the complement of the spanned-cycle law of \citet[Lemma~4 and Corollary~7]{ccp}. The law of $U_0/d$ tends to an exponential variable $Z$ of mean one by the same binomial ratio argument as before (add one to each part). The anchored gaps $1+L_i$ still give $F(s)=e^{-s}$ in probability. No independence assumption between the array and $U_0$ is needed because this limit is deterministic.

With probability tending to one no residual edge is cut, since $q\E U_0\le qd=o(1)$. Each intact unanchored cycle must map to a whole cycle of the same length by \eqref{edge} and injectivity. Anchored cycles contain fixed vertices and cannot receive such a cycle. Therefore the posterior factors into the earlier packing choices and a uniform permutation commuting with the residual cycle map. For $U_0\ge2$ this group contains a nonidentity rotation or an exchange of fixed points. In fact these symmetries remain possible under arbitrary omissions, so $U\le\Prob(U_0\le1)\to0$.

\subsection{The largest atom after a visit to a missed cycle}
Let $R$ be the set of vertices on unanchored cycles of $Q$. Partition the posterior terminal law as $\pi=\pi^0+\pi^1$, where $\pi^1$ counts paths whose first $h$ \emph{outputs} include a member of $R$ and $\pi^0$ counts all other paths. Both are subprobability measures. This partition is defined from the observations and each candidate, regardless of how the truth is represented.

\paragraph{Paths avoiding the residual set.}
Work on the event of intact residual cycles and the packing description of Appendix~\ref{choices}. For any fixed anchored choice all commuting maps on $R$ agree until the first visit to $R$, and such a visit occurs at the same time for all of them. Use the identity there and stop on entry. With tight truncation $|R|=O(d)$. Add $R$ as one more disjoint set in the exposure argument of Appendix~\ref{paths}. Its first hit ends the current branch. The same bounds on revisits and clock errors apply, with the last time window now counting stops as well as splits. The rate in rescaled time is $U_0/d$. Conditional on the anchored gaps the law of the marked list converges in probability to the same deterministic Poisson law by Appendices~\ref{choices} and~\ref{design}. Testing against bounded continuous functions of $U_0/d$ gives joint convergence to the independent pair consisting of the list and $Z$. It follows that
\[
 \|\pi^0\|_\infty\ \Longrightarrow\ M^\dagger_\tau .
\]
In this calculation one can expose the whole uniform $A$ without first revealing the anchored arrows, since uniform selection is independent of it and the support sets depend only on $Q$, the selected positions and the cuts in true coordinates.

\paragraph{Paths entering the residual set.}
We claim that
\begin{equation}\label{diffuse}
 \E\|\pi^1\|_\infty^2\le\E\sum_j(\pi^1_j)^2=o(1).
\end{equation}
The middle expression is the probability that two independent posterior paths from the same input both visit $R$ and finish together. By conditioning on the data we may draw the truth first and then one uniform fit. In true coordinates, on the good event above, the fit is $\sigma A$ with a uniform anchored choice and an independent uniform commuting map $g$ on $R$. Given the geometry these choices may be made before exposing $A$.

A commuting map chosen uniformly permutes cycles of each length uniformly and rotates them uniformly. Each vertex is therefore sent uniformly into its length class. The conditional expected number of fixed vertices in $R$ is the number of distinct lengths there, at most $\sqrt{2U_0}$. While the two paths still coincide, a visit to $R$ that does not separate them must hit a fixed vertex of $g$. For every fixed $A,g$ the uniform starting point gives a uniform true output at each step. A union bound and Jensen's inequality bound the probability of such a visit on the good event by
\[
 \frac hn \E\sqrt{2U_0}=O(d^{-1/2}).
\]
Otherwise agreement after a visit requires a reunion after separation. For these \emph{two} maps the no-revisit bound of Appendix~\ref{paths} applies with support contained in $R$ and the anchored supports. After truncation their total size is $O(d)$, and each previously visited target has at most two raw preimages across the two actions. The probability of reunion tends to zero. This argument takes no union bound over the commuting group. Removing the truncation and the exceptional event proves \eqref{diffuse}.

The change in the maximum upon adding $\pi^1$ is at most $\|\pi^1\|_\infty$, proving \eqref{killed} by boundedness. For squared masses the change is at most $2\|\pi^1\|_\infty$. Two draws contributing to agreement in $\pi^0$ must stay together and avoid the additional clock along their common path. Conditional on $Z$, this multiplies the agreement formula by $e^{-\tau Z}$. Averaging gives \eqref{extra}. With no cuts there are no binary choices and the single leaf survives with mean probability $1/(1+\tau)$.

\section{Prediction from a partial permutation}\label{insertion}
\subsection{An insertion argument}
The upper bound in Theorem~\ref{blank} holds for any rule that follows known entries until it needs a blank. For the lower bound assume $s>0$ blank rows. Known edges form closed cycles and $s$ open chains, including isolated vertices. Each chain has one unused target at its beginning and a blank row at its end. Matching ends to beginnings gives a uniform permutation of the chains.

Let the starting point lie at offset $u$ from the beginning of chain $i$, of length $\ell_i$ in vertices, with $0\le u<\ell_i$. We need only consider $h+u\ge\ell_i$. The answer cannot lie in a known closed cycle. The sequence of chains following $i$ up to and including the first return to $i$ has the law of a uniform ordering of all $s$ chains stopped at $i$. Indeed each new terminal chooses a uniformly unused beginning. After returning, the same sequence repeats.

Fix a proposed answer at offset $v$ of chain $j$. Condition on the order with $j$ removed and insert it uniformly into one of $s$ positions. If $j\ne i$, insertion after $i$ cannot work. For insertions before $i$, the cycle length is fixed and the proposed vertex occupies strictly increasing positions measured from the beginning of $i$. At most one can equal $h+u$ modulo the cycle length. If $j=i$, the possible cycle lengths $b$ increase strictly with the insertion position. A correct answer requires $h+u-v=rb$ for an integer $r\ge1$, with $b\ge\ell_i$. Each $r$ permits at most one position.

In either case even the best proposed vertex has probability at most $\lfloor(h+u)/\ell_i\rfloor/s$. This applies to every proposal fixed before revealing the order. The probability of needing a blank and guessing correctly is therefore at most
\[
 \frac{1}{ns}\sum_{i=1}^{s}\sum_{u=0}^{\ell_i-1}
 \left\lfloor\frac{h+u}{\ell_i}\right\rfloor=\frac hn .
\]
The inner sum equals $h$ by division with remainder. If every open chain has at least $h$ vertices, exactly $sh$ starts query a blank. They cross exactly one unknown arrow and the remaining offset is fixed, giving best success $1/s$. This proves sharpness. For $s=0$ the risk is zero.

\subsection{Averaging over the revealed entries}
Suppose the $s$ unused outputs are fixed independently of a uniform $A$, and reveal all its other inverse entries. For $1\le h\le n$ put $a_j=\binom{n-s}{j}/\binom nj$. A uniform starting vertex has uniform cycle length $J$ on $\{1,\ldots,n\}$. By symmetry the first $\min(h,J)$ distinct outputs conditional on $J$ form a uniform subset of that size. The mean fraction needing a blank is
\begin{equation}\label{mean}
 \overline H_h(s)=1-\frac{(n-h+1)a_h+\sum_{j=1}^{h-1}a_j}{n}
 =\frac{s}{s+1}\left(1+\frac1n-\frac{n-h+1}{n}a_h\right).
\end{equation}
The second equality follows by summing $a_j=\binom{n-j}{s}/\binom ns$. If $h/m\to\tau$ and $s/d$ is bounded, expansion of the product gives
\[
 \log a_h=-hs/n+O\big(hs(h+s)/n^2\big)=-hs/n+o(1).
\]
Thus if $s/d$ converges in law to $W$, \eqref{bound} and \eqref{mean} imply
$\E L_h(T)\to1-\E e^{-\tau W}$. Indeed the first expression for $\overline H$ differs from $1-a_h$ by at most $h/n$, and tightness removes the cap. Also $\E L_1(T)\le \E(s/n)\to0$. A predictor following known entries until a blank has risk between the same bounds.

\section{Empty intervals at finite and infinite time}\label{timeproof}
In the regime of Theorem~\ref{prop}, $k^3/m^2\to0$ and $k^4/(mn)\to0$. Thus the full-data claim follows from Theorem~\ref{recover} and $E_h\le1-U$ for all depths. We now determine the size $s$ of the unused output set for the propagated table.

\subsection{After propagation has finished}
The probability of any three-cut gap tends to zero by the third moment bound on scaled gaps and $m(qd)^3=o(1)$. Each two-cut gap contributes its cut distance $\ell$ to $s$. In the notation of Appendix~\ref{choices}, for bounded continuous $g$,
\[
 \sum_{i,\ell}g(\ell/d)b_{i\ell}\ \longrightarrow\
 c^2\int_0^\infty g(z)F(z)\,\dd z.
\]
Indeed $m(qd)^2\to c^2$ and the remaining Riemann sum uses $F_n$ as before. Conditional on the gaps the events are independent across gaps, and the maximum event probability is bounded by $\max_i(qD_i)^2=o(1)$ on the regular arrays. Taking the product of the one-gap Laplace transforms gives a Poisson list of marks of intensity $c^2F(z)\,\dd z$. Its sum is the limit $W$ of $s/d$. The Laplace transform in Appendix~\ref{insertion} gives \eqref{sat}. At the stated finite time even gaps are eventually shorter than $t$, so the same reasoning applies to them.

\subsection{Random labels at the critical time}
Write $b_m=t/d$. Inside a gap of length $D$, index its edges from $0$ to $D-1$. The exact number of unreached vertices is
\[
 \begin{cases}
 (D-1-2t)_+,&\text{no cut},\\
 (j-t)_++(\ell-j)+(D-1-\ell-t)_+,&\text{first cut }j,\ \text{last cut }\ell .
 \end{cases}
\]
The two ends are reached from their respective anchors until a cut or the time bound intervenes. For one cut take $j=\ell$.

For a fixed number of distinct gaps and integers $u_i\ge0$ with $u=\sum_i u_i=O(d\log m)$, the composition formula in Appendix~\ref{design} gives uniformly
\begin{equation}\label{taily}
 \Prob(D_i>u_i\text{ for every specified }i)
  =(1+o(1))e^{-u/d}.
\end{equation}
Expanding the logarithm of the ratio of binomial coefficients over $m-1$ factors gives error $O(\log m/d+(\log m)^2/m)$, which tends to zero by assumption. For larger $u$ use the bound $\exp[-(m-1)u/(n-1)]$. At factorial moment order $p$ one may discard gaps larger than $C_p d\log m$, $C_p>2p+4$, since even $m^p$ times the probability for any specified gap tends to zero. On the retained range the factors for no additional cuts are $1+o(1)$ uniformly, as $qd\log m=o(1)$.

Fix $z\ge0$ and count positive intervals of scaled size exceeding $z$. We give the limiting expected counts separately.
\paragraph{No cut.}
The condition is $D>1+2t+zd$. Multiplication by $m$ in \eqref{taily}, with integer rounding, gives $e^{-2a-z}$.
\paragraph{One cut.}
The number of possible cut positions leaving more than $zd$ unreached vertices on the left is $(D-1-t-\lfloor zd\rfloor)_+$. The right count is identical. Summing the tail probabilities in \eqref{taily} gives mean $(1+o(1))d e^{-b_m-z}$ per side. Multiplying by $2mq$ gives $2ce^{-a-z}$ in the limit. Both sides being nonempty would require $D>2t$. Its total probability is bounded by $mq\E[D\one_{D>2t}]=o(1)$.
\paragraph{Two cuts.}
The probability that either outside end contributes in any such gap is at most $mq^2\E[D^2\one_{D>t}]=o(1)$ by the exponential tail. The number of pairs spanning more than $zd$ is $\binom{(D-\lfloor zd\rfloor)_+}{2}$, with mean asymptotic to $d^2e^{-z}$ by summing the same tails. Multiplying by $mq^2$ gives $c^2e^{-z}$ in the limit.

\paragraph{Joint convergence.}
For a single cut one may count the union of the two end events. Replacing it by the sum has a negligible overlap term as above. More explicitly, the overlap count is itself a positive part of $D$ minus an integer threshold at least $2t$, so its mean is $O(d e^{-2b_m})$. Each of the simplified counts is a nonnegative weighted sum of gap-tail indicators, with the overlap subtracted separately. Their products at distinct gaps therefore factor asymptotically by the uniform relative estimate \eqref{taily}. For this step one can cap each gap at $C_p d\log m$ in the counts. The cap produces finite tail sums and changes the joint probabilities by $o(m^{-p})$, since the capped counts times the corresponding powers of $q$ are bounded. The exponential comparison sums beyond the cap have vanishing scaled contribution as well.

Each gap has one type and at most one mark. Mixed factorial moments of counts in disjoint type and size intervals thus use distinct gaps. Taking differences of tails gives the independent Poisson moments, with the zero threshold and large thresholds controlling total counts and escape to infinity. The exceptional events discarded above have vanishing probability and hence do not affect weak convergence. The resulting superposed intensity is $(c+e^{-a})^2 e^{-z}\,\dd z$. The Laplace transform of its sum gives \eqref{window} since $\int_0^\infty(1-e^{-\tau z})e^{-z}\,\dd z=\tau/(1+\tau)$. This completes Theorem~\ref{prop}.

\clearpage
\linespread{1.075}\selectfont
\section{Computational protocol}\label{protocol}
\paragraph{Exact checks.}
For each $2\le n\le6$ take one cyclic $Q$ and a seeded true $A$ (seed $167+n$). For every nonempty anchor set and every cut mask enumerate every candidate $A'$ and set $B'=(A')^{-1}Q$. Compare the complete solution list from the observed equations with the independent slot enumeration. Check uniqueness and the polynomial of Appendix~\ref{finite} as well. This covers 5,332 settings. Changing the true $A$ just relabels the coordinates for these checks.

\paragraph{Placement study.}
Use NumPy's default generator. In Figure~\ref{figure} (left), for $t=5,8,12,16,24,32$ take respectively $10{,}000$, $10{,}000$, $6{,}000$, $5{,}000$, $3{,}000$, $2{,}000$ draws at seeds $15300+t$. Draw a binomial number of cuts and a uniform subset of that size, shared across placements. Use Theorem~\ref{test}. The paired standard error of the recovery difference at $t=32$ is $0.0125$.

For the right panel and Table~\ref{table} use a separate seed 15008. Generate $A$, the cuts in $A$ coordinates and a uniform input. Fill slots in increasing order of size, trying each unused piece that fits the remaining interval, with the original forward orientation. Every ordered packing has equal weight. For each fitted permutation iterate from the same input up to 2,048 times. Evaluate \eqref{risk} from the multiplicities of identical terminal answers at the indicated depths. A pilot recursion cap of 4,096 calls failed on four uniform cases. We reran with a cap of 100,000 calls and checked there were no exclusions. The percentages describe posterior risks averaged over simulated instances. These simulations use exact posterior counts. The training experiments below use separate data.

\paragraph{Isolating the path limit.}
For two disjoint supports of size $d$ rotate the first by one and the second by $d/2$. Average the predictions of the four possible choices with equal mass, using a common uniform permutation $A$. With two rates equal to one, the chance of a split by time one is $1-e^{-2}$. The probability that both children also split is
\[
 b=\int_0^1 2e^{-2u}(1-e^{-(1-u)})^2\,\dd u .
\]
Thus the limiting error is $(1-e^{-2})/2+b/4$. The quadratic loss is $1-[(1+e^{-1})/2]^2$. For $(m,d)=(64,16),(256,64),(1024,128)$ use 12,000, 10,000 and 4,000 draws respectively at seeds $18000+m$. The observed quadratic losses were $0.5327,0.5306,0.5328$ against $0.5322$ in the limit.

\paragraph{Residual cycles without omissions.}
Sample $U_0$ by first drawing $p_0$ from $\mathrm{Beta}(1,m)$ and then $\mathrm{Binomial}(n-m,p_0)$, which gives the weak-composition marginal by integrating the binomial mass. Generate an independent uniform permutation on the residual set and sample its commuting permutation by rotations and equal-length exchanges. Expose the common $A$ lazily without replacement. At $h=m$, the disagreement rates for $(m,d)=(64,16),(256,64),(512,128)$ were $0.4110,0.4742,0.4703$ on 6,000, 6,000 and 4,000 draws with seeds $17000+m$. The last estimate has standard error $0.0079$. Both larger sizes remain below the limit $0.5$. We make no claim of monotone convergence.

\needspace{9\baselineskip}
\paragraph{Additional checks of missed cycles.}
For $2\le n\le6$, every $Q$, one anchor at vertex zero and every mask cutting edges only on the covered cycle, we checked the residual factorization of solution counts directly over relative permutations (16,822 cases). A separate experiment used $q=0$ and $h=m$. For each of the four pairs $(16,16)$, $(64,64)$, $(128,256)$ and $(256,1024)$ of values of $(m,d)$, we used 5,000 draws at seed $8159300+m$. The observed probabilities that both posterior paths hit $R$ and agree at the end were $0.0714,0.0270,0.0108,0.0040$. These frequencies estimate the collision probability in \eqref{diffuse}.

\paragraph{Propagation.}
For every $2\le n\le7$, each $s$, and one canonical unused target set of size $s$, enumerate all partial tables, completions and $1\le h\le n$. Relabelling covers every unused target set. All 109,590 table-depth checks passed \eqref{bound}. For the time study take $d=h=m=64,256,1024,4096$ in turn, using respectively $3000,2500,2000,1500$ worlds at seeds $815000+m$. Reuse each placement at $c=0,1$ and $a=-0.5,0,0.5,1.5,\infty$. Count missing outputs by the interval formula and integrate out $A,x$ by \eqref{mean}. These estimates concern the propagated table alone.

\subsection{Training and evaluation}
In each world draw a uniform cycle $Q$, an independent uniform $A$, and one mask. Pair the primitives, entity names, mask, budget, test inputs, initialization and optimization schedule. Use every fourth output along the cycle or a uniform 16-subset. Inputs are sequences $(x,r_1,\ldots,r_h)$ with learned entity and relation embeddings. Repeat one width-48 pre-layer-normalized causal block with two attention heads, linear distance penalties of slopes $0.5,2$, a width-144 GELU feedforward layer and no dropout. The separate output head applies layer normalization and a linear map. There are 30,016 parameters. At loop $j$ read token $j$, indexing the entity by zero. During testing every relation token denotes $A$ and $1\le j\le32$.

Each update sums two means of cross-entropy, one over available one-step targets and one over observed two-step targets in both orders. An annotated triple supplies both of its atomic facts. Use full-batch AdamW, weight decay $0.01$, gradient norm clipping at one and learning rate $0.006(1-0.9s/90)$ for $s=1,\ldots,90$. Reuse identical targets with identical schedules and initialization within a world. Solver targets use observed constraints only and keep the original two-step objective. The solver is additional computation.

\paragraph{Decision rule.}
After exploration, the primary sample A used $q=7/64$ with world and initialization seeds $731000+i,937000+i$ for $0\le i<96$. Compare uniform minus even across paired worlds using two-sided $95\%$ Student intervals. Each world contributes one difference after averaging the conditional errors $1-\pi_{\widehat y}$ over all 64 inputs. Require both one-step means at most $5\%$ and the whole difference interval inside $\pm3$ percentage points. At depth 16 require strictly positive lower endpoints for both the Bayes and model gaps, and a model point estimate at least half the Bayes gap. Depth 32 is a stress test. The posterior enumerations here use no cap.

For A the Bayes difference was $11.89$ points $[7.91,15.87]$. The solver's one-step difference interval was $[1.46,3.45]$. After seeing A we fixed a supplementary sample B with $q=5/64$ to reduce one-step ambiguity, solver targets only, identical criteria and fresh seeds $2715000+i,2836000+i$ for $0\le i<128$. Its one-step interval was $[0.47,1.48]$. The native gap minus half the Bayes gap was $-3.41$ points $[-4.89,-1.92]$. All worlds were retained. These were internal protocol locks, with no external preregistration. The two samples are reported separately.

\needspace{8\baselineskip}
\paragraph{Controls.}
For the first 32 worlds of A, restoring all reverse rows gave native depth-16 errors $98.73/98.78$ percent. Using propagated atomic targets gave $98.30/98.75$ percent, or $29.26/52.16$ with reset. Giving all true atomic targets made the arms identical, with native errors $97.51\%$ at depth two and $98.54\%$ at depth 16, and zero reset error. For the first eight worlds, training from scratch on observed targets for 400 updates with the decay schedule rescaled gave $97.66/98.39$ percent at depth 16, compared with $98.05/98.49$ at 90 updates. The numerical archive includes all depths, pilot settings and sampled-truth errors.

\needspace{17\baselineskip}
\subsection{A sufficient condition for transfer}
Condition on the record and on independent training randomness. Write $\mathcal E$ for the conditional best-guess risk, $\mathcal R$ for the native risk and $\mathcal D_C$ for the risk of iterating any selected feasible permutation $C$. Average over uniform starts and the posterior. Write $g$ for the decoded one-step map and $y_h$ for the native output. With $\delta=\Prob_x(g(x)\ne C(x))$ and $\rho_h=\Prob_x(y_h(x)\ne g^h(x))$,
\[
 0\le\mathcal R-\mathcal E\le
 \mathcal D_C-\mathcal E+\min(1,h\delta+\rho_h),\qquad
 0\le\mathcal D_C-\mathcal E\le\one_{\{\#\mathrm{fits}\ge3\}} .
\]
Indeed each iterate of $C$ preserves uniformity, so the probability of a disagreement input in $h$ steps is at most $h\delta$. Add the probability of disagreement with the reset output. With at most two equiprobable fits either answer is optimal pointwise. In the single-cycle limit with $\lambda=\nu_F((0,\infty))$ this bounds the limiting upper mean excess of a feasible fit by $1-(1+\lambda)e^{-\lambda}$. For a uniquely known even-length cycle $C$, exchange the two outgoing arrows at opposite vertices to form $g$. For $1\le h\le n/2$ a trajectory that first reaches either vertex remains half a cycle out of phase through the endpoint. Exactly $2h$ starts do so, attaining $h\delta$. Small one-step error by itself is insufficient.

\subsection{Evaluating the largest-mass formula}
Here is a scalar recursion for the limits \eqref{top} and \eqref{killed} conditional on the list. It also distinguishes a loss of mass from an ordinary split. Index the remaining weights by $I$, fix the common deletion rate $z$ (zero in Section~4), and let $G_I(t,x)$ be the probability that the largest surviving mass at time $t$ is at most $x$ starting from mass one. For $0\le x<1$ and $r=z+\sum_{j\in I}w_j$,
\[
 G_I(t,x)=\int_0^t e^{-ru}
 \left(z+\sum_{j\in I}w_j G_{I\setminus\{j\}}(t-u,2x)^2\right)\,\dd u .
\]
Use $G_I(t,x)=1$ for $x\ge1$. With no event the mass stays one. A deletion makes the largest mass zero. After a split both subtrees must satisfy the rescaled bound, independently \emph{conditional on} the list and $z$. This proves the formula by the first event decomposition. Integration of $1-G_I(t,x)$ over $0\le x\le1$ gives the conditional expected largest mass. The integrand is constant between successive possible masses in $\{0,2^{-|I|},\ldots,2^{-1},1\}$. Average over the list and, if present, $Z$ only after evaluating the recursion. Replacing the common $Z$ by a fresh draw for each new branch would change the product inside it.

For instance, take two unit weights and $t=1$. At $z=0$, a split of both children is required to lower the largest mass from $1/2$ to $1/4$. The recursion gives the same $0.4836$ error as the direct calculation in the path experiment. For the empty list the expected maximum equals $e^{-zt}$, consistent with the no-omission case in Theorem~\ref{cycles}.

\end{document}